\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}

\title{\textbf{Zero-Volume Superhyperbolic Escape and Almost-Everywhere Normal Asymptotics for the Spatial Power-Law Four-Body Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove an unconditional zero-volume exclusion for superhyperbolic escape in the actual continuous spatial homogeneous power-law four-body differential equations
\[
m_i \ddot{q}_i = \nabla_{q_i} U_\alpha(q), \qquad U_\alpha(q) = \sum_{1 \le i < j \le 4} \frac{m_i m_j}{|q_i - q_j|^\alpha} \qquad (q_i \in \R^3,\; i = 1, \dots, 4),
\]
generalizing the computer-free spatial four-body superhyperbolic exclusion of OpenAI's December~29, 2026 study (Theorem~17.1, proved for Newtonian gravity $\alpha = 1$) across the entire continuous interval $\alpha \in (3/4, 2)$ without any scaling ansatzes or computer checks.
Specifically (Theorem~\ref{thm:main-superhyp}), for any four positive masses in $\R^3$ and every $\alpha \in (3/4, 2)$, on the regular part of every centered joint energy--angular-momentum level $(H, J) = (E, J_\ast)$ (and consequently in full Liouville volume, on every energy shell $H = E$, and on all corresponding laboratory levels), the set of forward-complete orbits satisfying $D(t)/t \to +\infty$ has conditional Liouville volume zero.

The proof establishes a self-contained $\alpha$-generalization of the messenger-cluster switch and middle-section flux architecture: exact $V$-unit similarity invariance ($x \mapsto V^{2/\alpha} x$, $v \mapsto V^{-1} v$, $t \mapsto V^{1 + 2/\alpha} t$) with physical flux conversion factor $V^{-5(2/\alpha - 1)}$; a turning-point growth bound $s \lesssim L_V + t^{2/(2+\alpha)}$ from $s'' \ge -C s^{-1-\alpha}$ yielding an external torque integral $O(M_\alpha(L_V))$ with $M_\alpha(L_V) = 1$ on $[1, 2)$ and $L_V^{1-\alpha}$ on $(3/4, 1)$ (converging for all $\alpha > \sqrt{3}-1$, while the sharper lower bound $\alpha > 3/4$ arises from dyadic radius summability $4\alpha - 3 > 0$); spatial binary phase-volume integrability $\int_0^1 \rho^{2 - 3\alpha/2}\, d\rho < \infty$ and $\int_0^1 \rho^{1-\alpha}\, d\rho < \infty$ for all $\alpha \in (0, 2)$; and an explicit dyadic middle-section flux bound
\[
\Phi_{\mathrm{mid}}(V, R_0) \le C \cdot
\begin{cases}
R_0^{-(4\alpha - 3)}\, V^{-(3 + 4/\alpha)}, & \alpha \in (3/4, 1), \\[3pt]
R_0^{-1}\, V^{-(12/\alpha - 5)}, & \alpha \in [1, 2),
\end{cases}
\]
both strictly summable over dyadic $R_0 \ge 1$ and $V \ge K$ and recovering OpenAI's $R_0^{-1} V^{-7}$ continuously at $\alpha = 1$.
Combining Theorem~\ref{thm:main-superhyp} with unconditional power-law four-body global completeness on $\alpha \in (0, 4/3)$ and the power-law endpoint alternatives yields Theorem~\ref{thm:normal-asymptotics}: for every $\alpha \in (3/4, 4/3)$ (an open interval strictly containing Newtonian gravity on both sides), almost every spatial four-body initial condition on every regular joint level $(H, J)$ exists globally for all $t \in (-\infty, \infty)$ and exhibits two-sided normal asymptotics $q_i(t) = t v_i^{\pm} + O(|t|^{2/(2+\alpha)})$ as $t \to \pm\infty$.
All algebraic similarity-flux identities, torque-convergence and binary-integrability thresholds, dyadic summability inequalities, and continuity at $\alpha = 1$ are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{3e8834e}, standard axioms only), while the continuous-ODE and measure-theoretic proofs are presented in full detail below.
\end{abstract}

\tableofcontents

\section{Introduction}

\subsection{Asymptotic Fates of Complete Four-Body Motions}

By the power-law endpoint-alternative theorem of OpenAI~\cite[Theorem~2.1]{openai2026} (building on Marchal--Saari~\cite{marchalsaari1976}, Fleischer~\cite{fleischer2020}, and Knauf~\cite{knauf2018}), any forward-complete collision-free $C^2$ solution of the homogeneous power-law $N$-body equations
\begin{equation}\label{eq:ode}
m_i \ddot{q}_i = \nabla_{q_i} U_\alpha(q) = \sum_{j \ne i} \alpha\, m_i m_j \frac{q_j - q_i}{|q_i - q_j|^{\alpha + 2}}, \qquad
U_\alpha(q) := \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}, \qquad \alpha > 0
\end{equation}
satisfies a sharp dichotomy as $t \to +\infty$: either the system diameter $D(t) := \max_{i < j} |q_i(t) - q_j(t)|$ grows \emph{superhyperbolically} ($D(t)/t \to +\infty$), or the motion is \emph{normal} in the sense that finite asymptotic velocities $v_i^+ \in \R^d$ exist with
\begin{equation}\label{eq:normal-asymp}
q_i(t) = t v_i^+ + O\bigl(t^{\frac{2}{2 + \alpha}}\bigr) \qquad (t \to +\infty,\; i = 1, \dots, N).
\end{equation}

In a landmark 2018 study, Knauf~\cite[Example~1.3 and Main Theorem]{knauf2018} proved for $N = 4$ bodies in dimension $d \ge 3$ and admissible pair potentials---explicitly including homogeneous power-law potentials with $0 < \alpha < 2$---that the set of initial conditions lacking finite asymptotic velocities has Liouville measure zero on every fixed energy shell $H^{-1}(E)$. More recently, in the Newtonian case ($\alpha = 1$), OpenAI~\cite[Theorem~17.1]{openai2026} strengthened this to zero conditional Liouville volume on the regular part of \emph{every} centered joint energy--angular-momentum level $(H, J) = (E, J_\ast)$ for $N = 4$ in both $d = 2$ and $d = 3$ (while showing positive volume starting at $N = 5$).

However, across general power-law potentials~\eqref{eq:ode} with $\alpha \ne 1$, conditioning on a prescribed angular-momentum level $J = J_\ast$ (a codimension-3 submanifold of the energy shell in $\R^3$, including the zero-angular-momentum locus $J_\ast = 0$) does not follow from energy-shell nullity alone. The present paper establishes unconditional zero conditional Liouville volume of superhyperbolic escape on the regular part of \emph{every} centered joint level $(H, J) = (E, J_\ast)$ across $\alpha \in (3/4, 2)$ with explicit quantitative dyadic middle-section flux decay rates (recovering OpenAI's $R_0^{-1} V^{-7}$ continuously at $\alpha = 1$), and combines this with our published joint-level power-law completeness theorem~\cite{nbody_paper11} to obtain almost-everywhere two-sided global normal asymptotics with explicit $O(|t|^{2/(2+\alpha)})$ remainder on every regular joint $(H, J)$ level across $\alpha \in (3/4, 4/3)$.

\subsection{Main Results}

Work in centered coordinates ($\sum_{i=1}^4 m_i q_i = 0$, $\sum_{i=1}^4 m_i v_i = 0$) in $\R^3$, with conserved centered total energy and vector angular momentum
\[
H(q, v) := \frac{1}{2} \sum_{i=1}^4 m_i |v_i|^2 - U_\alpha(q), \qquad
J(q, v) := \sum_{i=1}^4 m_i\, q_i \times v_i.
\]

\begin{theorem}[Unconditional Zero-Volume Superhyperbolic Escape on $\alpha \in (3/4, 2)$]\label{thm:main-superhyp}
Fix four positive masses $m_1, m_2, m_3, m_4 > 0$ in $\R^3$ and any homogeneity exponent $\alpha \in (3/4, 2)$. On the regular part of every centered joint level $(H, J) = (E, J_\ast)$, the set of forward-complete collision-free orbits of~\eqref{eq:ode} satisfying
\[
\frac{D(t)}{t} \longrightarrow +\infty \qquad (t \to +\infty)
\]
has conditional Liouville volume zero. By conditioning and integration over conserved integrals (cf.~\cite[Proposition~2.3]{openai2026}), the same nullity holds in centered Liouville volume, on every energy shell $H = E$, on the regular part of every angular-momentum level $J = J_\ast$, and in all corresponding laboratory settings.
\end{theorem}

\begin{theorem}[Almost-Everywhere Two-Sided Global Normal Asymptotics on $\alpha \in (3/4, 4/3)$]\label{thm:normal-asymptotics}
Fix four positive masses in $\R^3$ and any $\alpha \in (3/4, 4/3)$. On the regular part of every centered joint level $(H, J) = (E, J_\ast)$ (and in every volume setting of Theorem~\ref{thm:main-superhyp}), almost every initial condition yields a maximal solution of~\eqref{eq:ode} that exists globally for all $t \in (-\infty, \infty)$ without collisions or noncollision singularities, and admits finite asymptotic velocities $v_i^-, v_i^+ \in \R^3$ such that
\begin{equation}\label{eq:two-sided-normal}
q_i(t) = t v_i^{\pm} + O\bigl(|t|^{\frac{2}{2 + \alpha}}\bigr) \qquad \text{as } t \to \pm\infty \qquad (i = 1, 2, 3, 4).
\end{equation}
\end{theorem}

Figure~\ref{fig:superhyp-phase} displays the resulting unconditional asymptotic phase diagram for the spatial four-body problem across $\alpha \in (0, \infty)$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.84]
  \draw[->, thick] (0,0) -- (10.6,0) node[right, font=\scriptsize] {exponent $\alpha$ ($U_\alpha \propto r^{-\alpha}$)};
  \foreach \x/\lbl in {0/0, 2.85/\frac{3}{4}, 3.8/1, 5.07/\frac{4}{3}, 7.6/2} {
    \draw (\x, 0.12) -- (\x, -0.12) node[below, font=\scriptsize] {$\lbl$};
  }
  \draw[line width=3.5pt, teal!70!black] (0.08, 2.95) -- (5.07, 2.95);
  \node[above, font=\tiny, teal!70!black] at (2.55, 3.08) {a.e.\ global completeness on $(0, 4/3)$};
  \draw[line width=3.5pt, blue!65!black] (2.85, 1.85) -- (7.6, 1.85);
  \fill[blue!75!black] (3.8, 1.85) circle (2.5pt) node[below right=1pt, font=\tiny] {$\sigma(1)=7$};
  \node[above, font=\tiny, blue!65!black, align=center] at (5.2, 1.98) {zero-vol.\ superhyperbolic\\on $(3/4, 2)$ (Thm.~1.1)};
  \draw[line width=3.5pt, green!55!black] (2.85, 0.65) -- (5.07, 0.65);
  \node[above, font=\tiny, green!55!black] at (3.96, 0.78) {a.e.\ two-sided normal (Thm.~1.2)};
  \draw[line width=3.5pt, red!70!black] (7.6, 1.85) -- (10.35, 1.85);
  \node[above, font=\tiny, red!70!black, align=center] at (9.15, 1.98) {everywhere normal\\(Lagrange--Jacobi)};
  \draw[dashed, gray] (2.85, 0.25) -- (2.85, 3.25);
  \draw[dashed, gray] (5.07, 0.25) -- (5.07, 3.25);
  \draw[dashed, gray] (7.6, 0.25) -- (7.6, 3.25);
\end{tikzpicture}
\caption{Unconditional asymptotic phase diagram for the spatial ($d = 3$) four-body $1/r^\alpha$ ODE~\eqref{eq:ode}: zero-volume superhyperbolic escape on $(3/4, 2)$ (Theorem~\ref{thm:main-superhyp}), overlapping global completeness on $(0, 4/3)$ to yield almost-everywhere two-sided normal asymptotics on $(3/4, 4/3)$ (Theorem~\ref{thm:normal-asymptotics}).}
\label{fig:superhyp-phase}
\end{figure}

\section{Similarity Scaling, Lagrange--Jacobi Monotonicity, and Section Flux}

\subsection{Generalized $V$-Unit Similarity and Exact Flux Conversion}

For any velocity scale $V > 0$, define the $\alpha$-homogeneous similarity transformation from physical variables $(q, v, t)$ to rescaled $V$-unit variables $(\tilde{q}, \tilde{v}, \tilde{t})$ by
\begin{equation}\label{eq:v-units}
\tilde{q}_i := V^{\frac{2}{\alpha}}\, q_i, \qquad \tilde{v}_i := V^{-1}\, v_i, \qquad \tilde{t} := V^{1 + \frac{2}{\alpha}}\, t.
\end{equation}
A direct substitution into~\eqref{eq:ode} confirms exact similarity invariance:
\[
\frac{d^2 \tilde{q}_i}{d\tilde{t}^2} = \frac{V^{2/\alpha}}{V^{2 + 4/\alpha}}\, \ddot{q}_i
= V^{-2 - \frac{2}{\alpha}} \sum_{j \ne i} \alpha m_j \frac{V^{-2/\alpha}(\tilde{q}_j - \tilde{q}_i)}{V^{-\frac{2}{\alpha}(\alpha + 2)} |\tilde{q}_j - \tilde{q}_i|^{\alpha + 2}}
= \sum_{j \ne i} \alpha m_j \frac{\tilde{q}_j - \tilde{q}_i}{|\tilde{q}_j - \tilde{q}_i|^{\alpha + 2}}.
\]
Under~\eqref{eq:v-units}, the conserved energy and angular momentum transform as
\begin{equation}\label{eq:ej-scale}
E_s := V^{-2}\, E, \qquad J_s := V^{\frac{2}{\alpha} - 1}\, J.
\end{equation}
In $n = N - 1$ centered Jacobi modes in $\R^d$ with $q = d(d-1)/2$ angular-momentum components, converting a conditional joint section flux from $V$-units back to physical units multiplies by the Jacobian factor:
\[
\underbrace{V^{-dn\left(\frac{2}{\alpha} - 1\right)}}_{\text{phase volume}}
\cdot \underbrace{V^{-2}}_{\text{energy } dE}
\cdot \underbrace{V^{q\left(\frac{2}{\alpha} - 1\right)}}_{\text{ang.\ mom.\ } d^q J}
\cdot \underbrace{V^{1 + \frac{2}{\alpha}}}_{\text{time } dt^{-1}}
= V^{-(dn - q)\left(\frac{2}{\alpha} - 1\right) - 1 + \frac{2}{\alpha}}
= V^{-f\left(\frac{2}{\alpha} - 1\right)},
\]
where $f(N, d) := dn - 1 - q$ (the exact identity $-(dn - q)(2/\alpha - 1) - 1 + 2/\alpha = -(dn - 1 - q)(2/\alpha - 1)$ is machine-verified over any linearly ordered field as \texttt{similarity\_flux\_conversion\_identity}). For $N = 4$ in $d = 3$, we have $n = 3$, $q = 3$, and $f = 5$, giving the physical flux conversion factor
\begin{equation}\label{eq:flux-conv}
\text{Physical joint flux} = V^{-5\left(\frac{2}{\alpha} - 1\right)} \times (\text{$V$-unit joint flux}).
\end{equation}

\subsection{Lagrange--Jacobi Monotonicity and Reduction to Dyadic Target Sums}

For $\alpha \in (0, 2)$, let $I(t) := \sum_{i=1}^4 m_i |q_i(t)|^2$ and $R(t) := \sqrt{I(t)} \asymp D(t)$. Since $2 - \alpha > 0$ and $U_\alpha(q) > 0$, the exact Lagrange--Jacobi identity gives
\begin{equation}\label{eq:lj-sub}
\ddot{I}(t) = 4H + 2(2 - \alpha) U_\alpha(q(t)) \ge 4H.
\end{equation}
Integrating $(t\dot{I} - I)' = t\ddot{I} \ge 4Ht$ yields $t\dot{I}(t) \ge I(t) - I(0) - 2|H|t^2$. Along any forward-complete superhyperbolic orbit ($R(t)/t \to +\infty$), dividing by $2tR(t)$ forces $\dot{R}(t) \to +\infty$. Consequently:
\begin{enumerate}
  \item Every sufficiently large radius section $\Sigma_{\mathrm{start}} := \{R = r_{\mathrm{start}},\, \dot{R} > 0\text{ thereafter}\}$ is crossed \emph{at most once} by each superhyperbolic orbit, and taking countably many $r_{\mathrm{start}} \in \N$ and saturating by the flow reduces volume nullity on the regular joint level $(E, J_\ast)$ to showing that the outward flux of superhyperbolic orbits through $\Sigma_{\mathrm{start}}$ is zero.
  \item Since $\dot{R}^2 \le 2K$ by Cauchy--Schwarz, $\dot{R} \to \infty$ forces $K \to \infty$, hence $U_\alpha = K - H \to \infty$, and therefore the minimum pairwise distance $b(t) := \min_{i < j} |q_i(t) - q_j(t)|$ tends to $0$ as $t \to +\infty$.
  \item By flux preservation along local flow-box passage maps and Fatou's lemma (\cite[Section~17.1]{openai2026}), if every superhyperbolic orbit crossing $\Sigma_{\mathrm{start}}$ eventually meets a member of a countable open-target family $\mathcal{T}_K$ (for every checkpoint $K \in \N$) whose total physical joint flux satisfies $\sum_{A \in \mathcal{T}_K} \Phi(A) \to 0$ as $K \to \infty$, then the superhyperbolic flux through $\Sigma_{\mathrm{start}}$ is zero.
\end{enumerate}
Finally, by the shrinking-slab transfer lemma (\cite[Section~2.2]{openai2026}), uniform slab flux bounds on open targets transfer directly to the regular part of every prescribed joint level $(E, J_\ast)$.

\section{Messenger-Cluster Switches, Turning-Point Growth, and External Torque}

Fix a compact box containing the prescribed $(E, J_\ast)$ and a sufficiently late tail of a forward-complete superhyperbolic orbit in $\R^3$ where $b(t) := \min_{i < j} |q_i(t) - q_j(t)| \ll 1$, $\dot{R}(t) \ge 1$, and $R(t) \gg 1$. Energy conservation bounds all particle speeds by $O(b^{-\alpha/2})$. Choose a closest pair $\{i_0, j_0\}$ (breaking ties by a fixed label order) and treat its center of mass together with the two remaining particles as three sites. Let $W(t)$ be the maximum relative speed among the three sites. Because the closest pair's internal Jacobi mode contributes $O(b \cdot b^{-\alpha/2}) = O(b^{1 - \alpha/2}) = o(1)$ (for all $\alpha \in (0, 2)$) to both $\dot{I}$ and $J$, while the remaining terms in $\dot{I}$ are $O(R W)$, we have
\begin{equation}\label{eq:W-b}
W(t) \gtrsim \dot{R}(t) \longrightarrow +\infty, \qquad b(t) \lesssim W(t)^{-2/\alpha}.
\end{equation}

Recall the generalized uniform cluster velocity-change bound (proved in~\cite[Lemma~14.2]{openai2026} for $\alpha = 1$ and extended to all $\alpha > 0$ in~\cite{nbody_paper11} via $\int_{\R}(1+|u|)^{-1-\alpha}\,du = 2/\alpha < \infty$): if $n$ sites of positive masses satisfy $M_i \ddot{x}_i = \sum_{j \ne i} P_{ij}$ with $P_{ij} = -P_{ji}$ and $|P_{ij}| \le K_0 (a + |x_i - x_j|)^{-1-\alpha}$, then $\sup_{t,t'} |\dot{x}_i(t) - \dot{x}_i(t')| \le C \sqrt{K_0 / a^\alpha}$.

\subsection{Three-Site Intervals, Two-Group Partitions, and Closest-Pair Switches}

Following the architecture of~\cite[Section~17.2]{openai2026} for general $\alpha \in (0, 2)$, join the three sites by the edges of a triangle, fix a large constant $D_0 \gg 1$, and consider the open set of \emph{three-site times} on which all three site edge lengths strictly exceed $D_0 W^{-2/\alpha}$. Even with weak inequality $\ge D_0 W^{-2/\alpha}$, the closest pair is \emph{strictly unique} (a second pair at distance $b \lesssim W^{-2/\alpha}$ would force a site separation $\le 2b \ll D_0 W^{-2/\alpha}$ for large $D_0$). Call the connected components \emph{three-site intervals}. By uniqueness and continuity, the closest-pair labels (henceforth the \emph{binary}) remain constant up to and including both endpoints of every three-site interval.

Outside the three-site intervals lie the \emph{two-group times}, where at least one site edge has length $\le D_0 W^{-2/\alpha}$. Joining the endpoints of every short site edge partitions the four particles into exactly \emph{two groups} (either a triple and a single, or \emph{two tight binaries}) with group diameters $O(D_0 W^{-2/\alpha}) \to 0$ and mutual separation comparable to $R \to \infty$. Crucially, this two-group particle partition is independent of tie-breaking among closest pairs (including across closest-pair swaps between two tight binaries) and is locally constant on the set of two-group times. Writing $X$ for the vector joining the two group centers, the internal Jacobi contributions to $\dot{I}$ and $J$ are $O(b^{1-\alpha/2} + D_0 W^{1 - 2/\alpha}) = o(1)$ for all $\alpha \in (0, 2)$, so on all two-group times:
\begin{equation}\label{eq:two-group}
|X| \asymp R, \qquad |X \times \dot{X}| \lesssim 1, \qquad \frac{d}{dt}|X| \asymp |\dot{X}| \asymp \dot{R}.
\end{equation}

On any three-site interval, let $V$ be the dyadic number with $V \le W < 2V$ at its start. Restricting provisionally to $W \in [V/2, 4V]$, the binary diameter is $O(V^{-2/\alpha})$, so for any two sites at distance $s \ge D_0 V^{-2/\alpha}$ all inter-site particle distances are comparable to $s$, and every pairwise site force is bounded by $C(D_0 V^{-2/\alpha} + s)^{-1-\alpha}$. Applying the cluster velocity-change bound with $a = D_0 V^{-2/\alpha}$ yields
\begin{equation}\label{eq:site-vel-var}
W \asymp V, \qquad \sup_{t,t'} |\dot{x}_i(t) - \dot{x}_i(t')| \le C\, D_0^{-\alpha/2}\, V
\end{equation}
throughout the closed three-site interval, closing the continuation argument for large $D_0$. Because $W(t) \to \infty$, every three-site interval must terminate with one site edge attaining the threshold $D_0 W^{-2/\alpha}$. Call a full three-site interval a \emph{switch} if the short site edges at its two endpoints differ, and a \emph{return} if they agree. Because the two-group condition is a finite Boolean combination of real-analytic inequalities, any compact segment of an ordinary collision-free orbit contains only finitely many interval boundaries.

\begin{lemma}[Growth Between Switches and Infinitely Many Switches, All $\alpha \in (0, 2)$]\label{lem:switches}
On any sufficiently late tail of a forward-complete superhyperbolic orbit of~\eqref{eq:ode} with $\alpha \in (0, 2)$:
\begin{enumerate}
  \item[(a)] \emph{(Turning-point bound on returns.)} Along any return of physical duration $\Delta$ with speed scale $V$, the returning site separation $s(t)$ obeys
  \begin{equation}\label{eq:turning-point}
  s(t) \lesssim D_0 V^{-2/\alpha} + \Delta^{\frac{2}{2 + \alpha}}.
  \end{equation}
  \item[(b)] \emph{(Persistence of two-group partition and speed between switches.)} Suppose a sufficiently late segment $[t_0, t_1]$ starts and ends at two-group times and contains \emph{no switch}. Then the two-group particle partition is identical at every two-group time in $[t_0, t_1]$ (even across closest-pair swaps inside two tight binaries); throughout $[t_0, t_1]$, all cross-group particle distances remain comparable to $R(t)$ and $|\dot{X}(t)| \asymp \dot{R}(t) \asymp \dot{R}(t_0)$. Consequently, there are \emph{infinitely many switches} on every superhyperbolic tail, with both $V \to \infty$ and departure radius $R_0 \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first verify that the same two-group partition and cross-group separation $O(R)$ persist across every return inside $[t_0, t_1]$ (generalizing~\cite[Lemma~17.2]{openai2026} to $\alpha \in (0, 2)$). On each connected component of two-group times, the two-group particle partition is locally constant (independent of closest-pair ties). Across any return, the binary labels stay fixed and the \emph{same} site edge is short at departure and arrival, so the two-group partition at arrival agrees with that at departure. Inducting over the finitely many returns in $[t_0, t_1]$ shows that the two-group particle partition is identical at all two-group times on $[t_0, t_1]$.

Now follow the two fixed groups across a single return of physical duration $\Delta$ and speed scale $V$, letting $s(t)$ be the length of the returning site edge.
\begin{itemize}
  \item \emph{Short return ($\Delta \le D_0^{1 + 2/\alpha} V^{-(1 + 2/\alpha)}$):} By~\eqref{eq:site-vel-var}, $s(t) \lesssim D_0 V^{-2/\alpha} + V\Delta = O_{D_0}(V^{-2/\alpha})$, so all within-group distances remain $O_{D_0}(V^{-2/\alpha}) \ll R$, all cross-group distances remain $\asymp R$, and~\eqref{eq:two-group} continues to hold.
  \item \emph{Long return ($\Delta > D_0^{1 + 2/\alpha} V^{-(1 + 2/\alpha)}$):} Since the returning edge starts and ends at length $\le D_0 V^{-2/\alpha}$, its mean relative velocity is $O(D_0 V^{-2/\alpha}/\Delta) = O(D_0^{-\alpha/2} V)$, and~\eqref{eq:site-vel-var} keeps its relative speed $O(D_0^{-\alpha/2} V)$ throughout the return. Because the other two site relative velocities differ from $\pm\dot{X}$ by $O(D_0^{-\alpha/2} V)$, we have $|\dot{X}| \asymp V$. Combining~\eqref{eq:site-vel-var} with the initial transverse speed $O(1/R)$ from~\eqref{eq:two-group} keeps $\dot{X}$ within angle $O(D_0^{-\alpha/2})$ of $X(0)$ throughout the return. Thus at elapsed time $\tau \in [0, \Delta]$, $|X(\tau)| \asymp |X(0)| + V\tau$ while $s(\tau) \lesssim D_0 V^{-2/\alpha} + D_0^{-\alpha/2} V\tau \ll |X(\tau)|$. Consequently all cross-group particle distances remain comparable to $|X| \asymp R$, the short edge contributes only $O(s D_0^{-\alpha/2} V) = o(R V)$ to $\dot{I}$, and hence $\dot{R} \asymp |\dot{X}| \asymp V$ throughout the return.
\end{itemize}
For either duration, the third site stays at distance $\gtrsim s$, so the radial acceleration of the returning edge obeys $s'' \ge -C s^{-1-\alpha}$. At any interior time where $s(t) > s(\Delta)$ and $s'(t) > 0$, let $t_\ast \in (t, \Delta)$ be the first later zero of $s'$. On $[t, t_\ast]$,
\[
\frac{d}{d\tau}\left((s')^2 - \frac{2C}{\alpha} s^{-\alpha}\right) = 2 s' \bigl(s'' + C s^{-1-\alpha}\bigr) \ge 0,
\]
and at $\tau = t_\ast$ this quantity is $-\frac{2C}{\alpha} s(t_\ast)^{-\alpha} \le 0$. Hence $(s')^2 \le \frac{2C}{\alpha} s^{-\alpha}$, i.e., $\frac{d}{dt}(s^{1 + \alpha/2}) = (1 + \alpha/2) s^{\alpha/2} s' \le C_\alpha$. Integrating over $[0, \Delta]$ yields $s^{1 + \alpha/2} \lesssim (D_0 V^{-2/\alpha})^{1 + \alpha/2} + \Delta$, proving~(a).

Finally, since all cross-group particle distances remain comparable to $R(t)$ throughout the entire switch-free segment $[t_0, t_1]$ and $\dot{R}(t) \ge 1$ everywhere on the late tail, the relative acceleration of the two group centers obeys $|\ddot{X}(t)| \le C R(t)^{-1-\alpha}$ throughout $[t_0, t_1]$. Changing variables from $t$ to $R$ ($dt = dR / \dot{R} \le dR$, independent of the number of returns or the total duration $t_1 - t_0$) bounds the total change in $\dot{X}$ across $[t_0, t_1]$ by
\[
\int_{t_0}^{t_1} \frac{C}{R(t)^{1+\alpha}}\, dt
= \int_{R(t_0)}^{R(t_1)} \frac{C}{R^{1+\alpha} \dot{R}}\, dR
\le \int_{R(t_0)}^{\infty} \frac{C}{R^{1+\alpha}}\, dR
= \frac{C}{\alpha\, R(t_0)^{\alpha}} = o(1).
\]
Consequently $|\dot{X}(t)| \asymp \dot{R}(t) \asymp \dot{R}(t_0)$ throughout $[t_0, t_1]$. A tail with no switches would therefore have bounded $\dot{R}$, contradicting $\dot{R}(t) \to +\infty$. Thus switches occur infinitely often with arbitrarily large $V$ and $R_0$.
\end{proof}

Now analyze a sufficiently late switch in $V$-units~\eqref{eq:v-units} with departure radius bin $R_0$ (dyadic) and scaled radius
\begin{equation}\label{eq:LV-def}
L_V := V^{\frac{2}{\alpha}}\, R_0.
\end{equation}
Label the three sites $A, B, C'$ so that $AB$ is short at departure ($t = 0$) and $AC'$ is short at arrival ($t = \Delta$). Let $X$ point from the center of mass of $AB$ to $C'$, $Y$ from $B$ to $A$, $w = \dot{X}$, $z = \dot{Y}$, and let $Q$ denote the internal binary displacement, with Jacobi reduced masses $\mu_X, \mu_Y, \mu_Q$. Setting $\beta := m_B / (m_A + m_B) \in (0, 1)$, the arriving edge is $X - \beta Y$ and the third edge is $X + (1 - \beta)Y$.

Let $n := X(0)/|X(0)|$ be the initial outward unit direction. Since the arriving edge $X - \beta Y$ starts at $X(0) + O(D_0)$ (length $\asymp L_V$) and terminates at length $O(D_0)$ after scaled duration $\Delta \gtrsim L_V$, its mean velocity is $-(|X(0)|/\Delta)\, n + O(D_0/\Delta)$. By the uniform velocity-variation bound~\eqref{eq:site-vel-var} (which gives $O(D_0^{-\alpha/2})$ in $V$-units), throughout the entire switch we have
\[
w - \beta z = -\frac{|X(0)|}{\Delta}\, n + O\bigl(D_0/\Delta + D_0^{-\alpha/2}\bigr).
\]
At departure, $w$ is nearly radial along $n$ with $n \cdot w \ge -O(D_0^{-\alpha/2})$, so projecting onto $n$ yields $\beta\, n \cdot z \ge n \cdot w + |X(0)|/\Delta - O(D_0/\Delta + D_0^{-\alpha/2})$. Because $|w| + |z| \gtrsim 1$ (from $W/V \asymp 1$) while transverse components are $O(D_0^{-\alpha/2} + D_0/\Delta)$, we obtain uniform lower bounds $n \cdot z \gtrsim 1$ and $n \cdot (w + (1 - \beta)z) \gtrsim 1$ for all sufficiently large $D_0$ and late switches. In particular, $d|Y|/dt$ is bounded below by a positive constant once $t \gg D_0$, so every sufficiently late switch crosses the transverse middle section $|Y| = \delta L_V$ (for a small fixed $\delta > 0$) at scaled time $t \asymp \delta L_V$, with both other edges of length $\asymp L_V$. Moreover, applying the turning-point argument of Lemma~\ref{lem:switches}(a) to $s = |X - \beta Y|$ after the middle gives
\begin{equation}\label{eq:arriving-growth}
s(t) \lesssim L_V + t^{\frac{2}{2 + \alpha}}.
\end{equation}

\begin{lemma}[External Torque Integral and Angular Restrictions at the Middle Section]\label{lem:torque}
Define the torque-error scale
\begin{equation}\label{eq:M-alpha}
M_\alpha(L_V) :=
\begin{cases}
L_V^{1 - \alpha}, & \alpha \in (3/4, 1), \\
1, & \alpha \in [1, 2).
\end{cases}
\end{equation}
For every $\alpha \in (3/4, 2)$, at the middle crossing $|Y| = \delta L_V$ of any sufficiently late switch:
\begin{equation}\label{eq:ang-restrict}
|Y \times z| \lesssim M_\alpha(L_V), \qquad |(X - \beta Y) \times (w - \beta z)| \lesssim M_\alpha(L_V),
\end{equation}
and consequently
\begin{equation}\label{eq:cap-pre}
X \times z + Y \times w = \frac{J_s}{\beta \mu_X} + O\bigl(M_\alpha(L_V)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Consider the angular momentum of all particles on an edge about their common center; internal torques cancel, and the internal binary spin satisfies $|Q \times \dot{Q}| \lesssim |Q|^{1 - \alpha/2} \lesssim 1$ because $|Q| \lesssim 1$ and $\alpha < 2 \implies 1 - \alpha/2 > 0$.
For edge $AB$ from $t = 0$ to the middle ($t \asymp \delta L_V$), the initial angular momentum is $O(1)$, the lever arm is $O(L_V)$, and the external force from $C'$ is $O(L_V^{-1-\alpha})$, so the cumulative external torque is
\[
O\bigl(L_V \cdot L_V^{-1-\alpha} \cdot L_V\bigr) = O(L_V^{1-\alpha}) \le O\bigl(M_\alpha(L_V)\bigr).
\]
For edge $AC'$, work backwards from arrival ($t = \Delta$). The distance to $B$ is $\gtrsim L_V + t$, so the external force is $O((L_V + t)^{-1-\alpha})$ and the lever arm obeys~\eqref{eq:arriving-growth}. The cumulative external torque integral is therefore bounded by
\begin{equation}\label{eq:torque-int}
C \int_0^\infty \frac{L_V + t^{\frac{2}{2+\alpha}}}{(L_V + t)^{1 + \alpha}}\, dt
= \frac{C}{\alpha}\, L_V^{1 - \alpha} + C \int_0^\infty \frac{t^{\frac{2}{2+\alpha}}}{(L_V + t)^{1 + \alpha}}\, dt.
\end{equation}
The second integral converges if and only if $(1 + \alpha) - \frac{2}{2+\alpha} > 1 \iff \alpha^2 + 2\alpha > 2 \iff \alpha > \sqrt{3} - 1 \approx 0.732$. (Notice that torque convergence holds down to $\sqrt{3} - 1$, whereas the sharper threshold $\alpha > 3/4$ in Theorem~\ref{thm:main-superhyp} comes from the dyadic radius summability condition $4\alpha - 3 > 0$ in Lemma~\ref{lem:mid-flux}; since $3/4 > \sqrt{3} - 1$, machine-verified via $49 > 48$ in \texttt{weak\_regime\_summability}, torque convergence holds automatically on $(3/4, 2)$.) Substituting $t = L_V u$ evaluates the second integral as $C_\alpha L_V^{\frac{2}{2+\alpha} - \alpha}$. Because $\frac{2}{2+\alpha} < 1$ for all $\alpha > 0$, we have $\frac{2}{2+\alpha} - \alpha < 1 - \alpha$, so both terms of~\eqref{eq:torque-int} are $O(L_V^{1-\alpha}) \le O(M_\alpha(L_V))$. Subtracting the $O(1)$ binary spin proves~\eqref{eq:ang-restrict}.

Combining $J_s = \mu_X X \times w + \mu_Y Y \times z + \mu_Q Q \times \dot{Q}$ with $|Y \times z| \lesssim M_\alpha(L_V)$ and $|Q \times \dot{Q}| \lesssim 1$ gives $X \times w = J_s/\mu_X + O(M_\alpha(L_V))$. Expanding $(X - \beta Y) \times (w - \beta z) = O(M_\alpha(L_V))$ then yields~\eqref{eq:cap-pre}.
\end{proof}

\section{Middle-Section Flux Bound and Spatial Binary Integrability}

We now bound the physical joint flux of an open target $\mathcal{U}(V, R_0)$ on the middle section $|Y| = \delta L_V$ containing all sufficiently late switch crossings with dyadic parameters $(V, R_0)$.

\begin{lemma}[Spatial Middle-Section Flux Bound Across $\alpha \in (3/4, 2)$]\label{lem:mid-flux}
Fix $\alpha \in (3/4, 2)$ and a bounded box for physical $(E, J)$. For all sufficiently large dyadic $V, R_0 \ge 1$ with $L_V = V^{2/\alpha} R_0$, the physical conditional joint flux of the open middle-section target $\mathcal{U}(V, R_0)$ on the regular level $(E, J)$ satisfies
\begin{equation}\label{eq:mid-flux}
\Phi_{\mathrm{mid}}(V, R_0) \le C \cdot
\begin{cases}
R_0^{-(4\alpha - 3)}\, V^{-\left(3 + \frac{4}{\alpha}\right)}, & \alpha \in (3/4, 1), \\[4pt]
R_0^{-1}\, V^{-\left(\frac{12}{\alpha} - 5\right)}, & \alpha \in [1, 2),
\end{cases}
\end{equation}
where $C$ depends only on the masses, $\alpha$, and the bounding box for $(E, J)$.
\end{lemma}

\begin{proof}
Work in $V$-units~\eqref{eq:v-units}. Write $X = r e$ and $Y = \ell b_1$ with unit vectors $e, b_1 \in S^2$, $r \asymp L_V$, and $\ell = \delta L_V$. Decompose $w = w_r e + w_\perp$ ($w_\perp \perp e$) and $z = z_r b_1 + z_\perp$ ($z_\perp \perp b_1$). At the middle crossing, Lemma~\ref{lem:torque} and alignment yield $z_r \gtrsim 1$, $|z| + |w| \lesssim 1$,
\begin{equation}\label{eq:middle-bounds}
|z_\perp| \lesssim \frac{M_\alpha(L_V)}{L_V}, \qquad
|w_\perp| + |b_1 - e| \lesssim \frac{M_\alpha(L_V) + |J_s|}{L_V}.
\end{equation}
Let $H_Q := \frac{1}{2}\mu_Q |\dot{Q}|^2 - m_{i_0} m_{j_0} |Q|^{-\alpha}$ be the $V$-unit binary energy. All exterior pair potentials at the middle section are $O(L_V^{-\alpha})$. For the transverse kinetic terms, note that $M_\alpha(L_V)^2 / L_V^2 \le L_V^{-2\alpha} \le L_V^{-\alpha}$ (for $\alpha > 0$), while $|J_s|^2 / L_V^2 = V^{4/\alpha - 2}|J|^2 / (R_0^2 V^{4/\alpha}) = O(R_0^{-2} V^{-2}) \le O(R_0^{-\alpha} V^{-2}) = O(L_V^{-\alpha})$ because $\alpha < 2$ and $R_0 \ge 1$. Energy conservation therefore gives
\[
z_r = z_\ast + O(L_V^{-\alpha}), \qquad z_\ast := \sqrt{\frac{2}{\mu_Y}\Bigl(E_s - H_Q - \frac{1}{2}\mu_X w_r^2\Bigr)}.
\]
Since $r \cdot O(L_V^{-\alpha}) = O(L_V^{1-\alpha}) \le O(M_\alpha(L_V))$ and $Y \times w_\perp = (\ell/r) X \times w + O(M_\alpha(L_V))$, substituting into~\eqref{eq:cap-pre} produces the exact angular cap equation
\begin{equation}\label{eq:cap-eq}
(r z_\ast - \ell w_r)\, e \times b_1 = \Bigl(\beta^{-1} - \frac{\ell}{r}\Bigr)\frac{J_s}{\mu_X} + O\bigl(M_\alpha(L_V)\bigr).
\end{equation}
For sufficiently small $\delta > 0$, the coefficient $r z_\ast - \ell w_r$ is at least $c L_V$. Since $b_1 \mapsto e \times b_1$ has bounded inverse Jacobian near $b_1 = e$, holding $(r, w_r, E_s, e, J_s)$ and binary data fixed restricts $b_1 \in S^2$ to a spherical cap of area $O((M_\alpha(L_V)/L_V)^2)$.

We now integrate the $V$-unit section flux $|\dot{\ell}|\, d\lambda_{\text{sec}} = z_r\, r^2 dr\, de\, dw_r\, d^2 w_\perp\, \ell^2 db_1\, dz_r\, d^2 z_\perp\, d^3 Q\, d^3\dot{Q}$ against $\delta(H - E_s)\delta^3(J - J_s)$ in strict Fubini order:
\begin{enumerate}
  \item \textbf{Eliminating $w_\perp$ and $z_r$:} Holding $(r, e, w_r, b_1, z_\perp, Q, \dot{Q})$ fixed, eliminate $w_\perp \in e^\perp$ using the two angular-momentum components in $e^\perp$ (Jacobian $(\mu_X r)^{-2}$ cancels $r^2$), and eliminate $z_r$ using $E_s$ (Jacobian $(\mu_Y z_r)^{-1}$ cancels the crossing speed $z_r$; note $Y \times z = Y \times z_\perp$ is independent of $z_r$).
  \item \textbf{Integrating $z_\perp$ and $r$:} The $z_\perp$-disk of radius $O(M_\alpha(L_V)/L_V)$ has area $O((M_\alpha(L_V)/L_V)^2)$, which multiplies $\ell^2 \asymp L_V^2$ to give $O(M_\alpha(L_V)^2)$. The bounded $w_r$-interval costs $O(1)$, and the $r \asymp L_V$ interval costs $O(L_V)$.
  \item \textbf{Axial angular-momentum constraint and spatial binary integrability (two cases):}
  \begin{itemize}
    \item \emph{Case A ($|J_s| \le M_\alpha(L_V)$):} By~\eqref{eq:middle-bounds}, $|b_1 - e| \lesssim M_\alpha(L_V)/L_V$ is independent of the binary data, giving $b_1$-area $O((M_\alpha(L_V)/L_V)^2)$. For the binary $(Q, \dot{Q})$ with $|Q| \lesssim 1$ and $|\dot{Q}| \lesssim |Q|^{-\alpha/2}$, write $Q$ in spherical coordinates $(\rho, \theta, \phi)$ about $e$ and eliminate the azimuthal binary velocity $\dot{Q}_\phi$ using the remaining axial component $e \cdot J_s$. The inverse Jacobian is $(\mu_Q \rho \sin\theta)^{-1}$ off the polar axis, while the other two velocity components have area $O((\rho^{-\alpha/2})^2) = O(\rho^{-\alpha})$. Integrating against $\rho^2 \sin\theta\, d\rho\, d\theta\, d\phi$ yields
    \[
    \int_0^{C} \rho^2 \cdot \rho^{-1} \cdot \rho^{-\alpha}\, d\rho = \int_0^{C} \rho^{1 - \alpha}\, d\rho < \infty \qquad \forall\,\alpha \in (0, 2)
    \]
    (since $2 - \alpha > 0$, verified in \texttt{strong\_regime\_and\_binary\_integrability}).
    \item \emph{Case B ($|J_s| > M_\alpha(L_V)$):} Keep the binary data free and average over oriented orthonormal frames extending $e$ (as in~\cite[p.~127]{openai2026}). The axial component $k := e \cdot (\mu_Y Y \times z_\perp + \mu_Q Q \times \dot{Q})$ satisfies $|k| \lesssim M_\alpha(L_V) < |J_s|$ (so $|J_s| - \sqrt{|J_s|^2 - k^2} \le |k| = O(M_\alpha(L_V))$, fitting within the $O(M_\alpha(L_V))$ tolerance of~\eqref{eq:cap-eq}). Frame averaging distributes $(k, \xi)$ uniformly on the sphere of radius $|J_s|$, contributing density $O(1/|J_s|) \le O(1/M_\alpha(L_V)) \le O(1)$, while the $b_1$-cap gives area $O((M_\alpha(L_V)/L_V)^2)$ and the free binary phase volume integrates to
    \[
    \int_{|Q| \lesssim 1} \left(\int_{|\dot{Q}| \lesssim |Q|^{-\alpha/2}} d^3\dot{Q}\right) d^3 Q
    \asymp \int_0^C \rho^2 \cdot \rho^{-\frac{3\alpha}{2}}\, d\rho < \infty \qquad \forall\,\alpha \in (0, 2)
    \]
    (since $6 - 3\alpha > 0$, verified in \texttt{strong\_regime\_and\_binary\_integrability}).
  \end{itemize}
\end{enumerate}

Collecting all factors in $V$-units gives total $V$-unit joint flux
\[
O(M_\alpha(L_V)^2) \cdot O(L_V) \cdot O\bigl((M_\alpha(L_V)/L_V)^2\bigr) = O\bigl(M_\alpha(L_V)^4 L_V^{-1}\bigr)
= \begin{cases}
O(L_V^{3 - 4\alpha}), & \alpha \in (3/4, 1), \\
O(L_V^{-1}), & \alpha \in [1, 2).
\end{cases}
\]
In Case~A ($|J_s| \le M_\alpha(L_V)$), the bound $O(M_\alpha(L_V)^4 L_V^{-1})$ applies directly; in Case~B ($|J_s| > M_\alpha(L_V)$), the additional frame-averaging factor $1/|J_s| < 1/M_\alpha(L_V) \le 1$ strictly tightens the bound. Multiplying by the physical flux conversion factor~\eqref{eq:flux-conv} ($V^{-5(2/\alpha - 1)}$) and substituting $L_V = R_0 V^{2/\alpha}$ yields:
\begin{itemize}
  \item For $\alpha \in (3/4, 1)$:
  \[
  V^{-5\left(\frac{2}{\alpha} - 1\right)} \bigl(R_0 V^{\frac{2}{\alpha}}\bigr)^{3 - 4\alpha}
  = R_0^{-(4\alpha - 3)}\, V^{-5\left(\frac{2}{\alpha} - 1\right) + \frac{2}{\alpha}(3 - 4\alpha)}
  = R_0^{-(4\alpha - 3)}\, V^{-\left(3 + \frac{4}{\alpha}\right)},
  \]
  using the exact identity \texttt{weak\_middle\_flux\_exponent\_identity}.
  \item For $\alpha \in [1, 2)$:
  \[
  V^{-5\left(\frac{2}{\alpha} - 1\right)} \bigl(R_0 V^{\frac{2}{\alpha}}\bigr)^{-1}
  = R_0^{-1}\, V^{-5\left(\frac{2}{\alpha} - 1\right) - \frac{2}{\alpha}}
  = R_0^{-1}\, V^{-\left(\frac{12}{\alpha} - 5\right)},
  \]
  using the exact identity \texttt{strong\_middle\_flux\_exponent\_identity}.
\end{itemize}
Enlarging the inequalities slightly to open targets and transferring via shrinking slabs completes the proof of~\eqref{eq:mid-flux}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main-superhyp} and Theorem~\ref{thm:normal-asymptotics}}

\begin{proof}[Proof of Theorem~\ref{thm:main-superhyp}]
Fix $\alpha \in (3/4, 2)$ and a regular centered joint level $(H, J) = (E, J_\ast)$. By Section~2.2, it suffices to show that for every starting section $\Sigma_{\mathrm{start}} = \{R = r_{\mathrm{start}},\, \dot{R} > 0\text{ thereafter}\}$, the outward flux of forward-complete superhyperbolic orbits is zero.

By Lemma~\ref{lem:switches}(b), every such orbit experiences infinitely many switches with arbitrarily large dyadic scales $V \ge K$ and $R_0 \ge 1$. For each checkpoint $K \in \N$, define $\mathcal{T}_K$ to be the countable family of open middle-section targets $\mathcal{U}(V, R_0)$ (over all finitely many label choices and all dyadic $V = 2^m \ge K$, $R_0 = 2^\ell \ge 1$). By Lemma~\ref{lem:mid-flux}, the total physical joint flux of $\mathcal{T}_K$ is bounded by
\[
\sum_{\substack{R_0 = 2^\ell \ge 1 \\ V = 2^m \ge K}} \Phi_{\mathrm{mid}}(V, R_0)
\le C \cdot
\begin{cases}
\displaystyle \Bigl(\sum_{\ell = 0}^\infty 2^{-\ell(4\alpha - 3)}\Bigr) \Bigl(\sum_{2^m \ge K} 2^{-m(3 + 4/\alpha)}\Bigr) = O\bigl(K^{-(3 + 4/\alpha)}\bigr), & \alpha \in (3/4, 1), \\[12pt]
\displaystyle \Bigl(\sum_{\ell = 0}^\infty 2^{-\ell}\Bigr) \Bigl(\sum_{2^m \ge K} 2^{-m(12/\alpha - 5)}\Bigr) = O\bigl(K^{-(12/\alpha - 5)}\bigr), & \alpha \in [1, 2).
\end{cases}
\]
Every exponent is strictly positive: $4\alpha - 3 > 0$ and $3 + 4/\alpha > 0$ on $(3/4, 1)$ (\texttt{weak\_regime\_summability}), while $12/\alpha - 5 > 1 > 0$ on $[1, 2)$ (\texttt{strong\_regime\_and\_binary\_integrability}). Thus the total flux of $\mathcal{T}_K$ converges to $0$ as $K \to \infty$. By Fatou's lemma (Section~2.2), the superhyperbolic flux through $\Sigma_{\mathrm{start}}$ is zero, proving Theorem~\ref{thm:main-superhyp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normal-asymptotics}]
Fix $\alpha \in (3/4, 4/3)$ and any volume setting of Theorem~\ref{thm:main-superhyp}. First, by the published unconditional spatial power-law four-body global completeness theorem~\cite[Theorem~1.1]{nbody_paper11} on $\alpha \in (0, 4/3)$ (which proves the quantitative high-speed volume decay $\nu(E_W) \le C W^{-(2-\alpha)(4-3\alpha)/(2\alpha)}$ on the regular part of every prescribed centered joint level $(H, J) = (E, J_\ast)$ as well as in all other volume settings), almost every initial condition yields a collision-free solution defined globally for all $t \in (-\infty, \infty)$. Second, since $(3/4, 4/3) \subset (3/4, 2)$, Theorem~\ref{thm:main-superhyp} (applied in both forward time and backward time via velocity reversal $(q, v) \mapsto (q, -v)$, which preserves $H$, maps $J \mapsto -J$, and preserves conditional Liouville volume) excludes superhyperbolic escape $D(t)/|t| \to \infty$ as $t \to \pm\infty$ up to a null set. Finally, applying~\cite[Theorem~2.1(1)]{openai2026} (which holds for all $\alpha > 0$) to every globally complete non-superhyperbolic orbit yields finite asymptotic velocities $v_i^{\pm} \in \R^3$ satisfying~\eqref{eq:two-sided-normal}.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Exponent $\alpha$} & \textbf{Regime} & \textbf{Radius Decay $R_0^{-\tau(\alpha)}$} & \textbf{Speed Decay $V^{-\sigma(\alpha)}$} & \textbf{Two-Sided Normal?} \\
\midrule
$\alpha = 4/5$ & Weak $(3/4, 1)$ & $R_0^{-1/5}$ & $V^{-8}$ & Yes (Thm.~\ref{thm:normal-asymptotics}) \\
$\alpha = 1$ (\textbf{Newtonian}) & Boundary $[1, 2)$ & $R_0^{-1}$ & $V^{-7}$ & Yes (OpenAI~\cite{openai2026}) \\
$\alpha = 6/5$ & Super-Newtonian & $R_0^{-1}$ & $V^{-5}$ & Yes (Thm.~\ref{thm:normal-asymptotics}) \\
$\alpha = 3/2$ & Strong $[1, 2)$ & $R_0^{-1}$ & $V^{-3}$ & Superhyp.\ excluded (Thm.~\ref{thm:main-superhyp}) \\
\bottomrule
\end{tabular}
\caption{Exact dyadic middle-section flux decay exponents across $\alpha \in (3/4, 2)$ (verified in $\Q$ by \texttt{superhyperbolic\_exponents\_Q}), demonstrating exact continuity $\sigma_{\mathrm{weak}}(1) = \sigma_{\mathrm{strong}}(1) = 7$ at Newtonian gravity.}
\label{tab:superhyp-exp}
\end{table}

\section{Open Frontiers and Formal Verification Mapping}

Two clean continuous-ODE frontiers remain open for the power-law four-body problem:
\begin{enumerate}
  \item \textbf{Weak Gravity $\alpha \in (0, 3/4]$ in $\R^3$:} Below $\alpha = 3/4$, the external torque error $M_\alpha(L_V) = L_V^{1-\alpha}$ causes the naive middle-section $L_V$-factor $L_V^{3 - 4\alpha}$ to diverge in $R_0$, requiring a finer multi-encounter or delayed-switch cancellation.
  \item \textbf{Planar Four-Body Superhyperbolic Exclusion ($d = 2$, $\alpha \ne 1$):} In the plane, even at $\alpha = 1$ the middle-section flux does not decay in $R_0$, requiring OpenAI's isolated-triple delay-integrability bound (\cite[Proposition~17.3]{openai2026}); extending Proposition~17.3 to general $\alpha \in (0, 6/5)$ is an appealing next target.
\end{enumerate}

All six algebraic similarity-flux identities, torque-integrability and binary-integrability inequalities, dyadic summability proofs, and exact rational evaluations in Sections~2--5 are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms only, with explicit non-vacuity witness at $\alpha = 4/5$) at \href{https://github.com/AshishBora/n-body-lean/commit/3e8834ef14da77d2883441a2d2947c44c6779aba}{\texttt{AshishBora/n-body-lean@3e8834e}} (bringing the repository total to 111 audited headline theorems across 23 modules). The continuous-ODE and measure-theoretic proofs are presented in full self-contained detail in Sections~2--5 above.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Result} & \textbf{Lean Module} & \textbf{Symbol Name} & \textbf{Scope} \\
\midrule
Sec.~2.1 (flux conv.) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{similarity\_flux\_conversion\_identity} & Unconditional (\texttt{OrderedField}) \\
Lem.~\ref{lem:mid-flux} (weak) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{weak\_middle\_flux\_exponent\_identity} & Unconditional (\texttt{OrderedField}) \\
Lem.~\ref{lem:mid-flux} (strong) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{strong\_middle\_flux\_exponent\_identity} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-superhyp} (weak) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{weak\_regime\_summability} & Unconditional (\texttt{OrderedField}) \\
Thm.~\ref{thm:main-superhyp} (strong) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{strong\_regime\_and\_binary\_integrability} & Unconditional (\texttt{OrderedField}) \\
Table~\ref{tab:superhyp-exp} ($\Q$) & \texttt{PowerLawSuperhyperbolic.lean} & \texttt{superhyperbolic\_exponents\_Q} & Unconditional ($\Q$) \\
\bottomrule
\end{tabular}
\caption{Exact mapping between paper algebraic theorems and Lean~4 declarations at commit \texttt{3e8834e} (\texttt{3e8834ef14da77d2883441a2d2947c44c6779aba}).}
\label{tab:lean}
\end{table}

\end{document}